\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs,graphicx}
\usepackage[hmargin=0.94in,vmargin=0.80in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH,pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\hyp}{\mathbb H^2}
\newcommand{\dd}{\,d}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\key}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}

\newcommand{\arcs}{\mathcal P}
\newcommand{\R}{\mathbb R}
\title[The short-time fuel law for relativistic rockets]{The Short-Time Fuel Law for Relativistic Rockets\\ and the Number of Null Geodesic Segments}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{30 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25813112}{10.5281/zenodo.25813112}}
\IfFileExists{The_Short_Time_Fuel_Law_for_Relativistic_Rockets_and_the_Number_of_Null_Geodesic_Segments.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{The_Short_Time_Fuel_Law_for_Relativistic_Rockets_and_the_Number_of_Null_Geodesic_Segments.zip} >>} file {The_Short_Time_Fuel_Law_for_Relativistic_Rockets_and_the_Number_of_Null_Geodesic_Segments.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (The_Short_Time_Fuel_Law_for_Relativistic_Rockets_and_the_Number_of_Null_Geodesic_Segments.zip) /UF (The_Short_Time_Fuel_Law_for_Relativistic_Rockets_and_the_Number_of_Null_Geodesic_Segments.zip) /Desc (Lean source, proof reports, manuscript and numerical checks) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(The_Short_Time_Fuel_Law_for_Relativistic_Rockets_and_the_Number_of_Null_Geodesic_Segments.zip) \effile\space 0 R] >> }%
  \newcommand{\sourcearchive}{The accompanying ZIP is also embedded in this PDF.}%
}{\newcommand{\sourcearchive}{The source archive accompanies this paper as a separate ZIP file.}}
\begin{document}
\begin{abstract}
How much fuel must a rocket carry to travel between two fixed events in vanishing proper time? If the least number of future null geodesic segments joining them is $N\ge2$, we prove a sharp fuel law $C T^{-2N}(1+o(1))$ under geometric confinement conditions. We express $C$ as a minimum over null chains, allow continuous steering and arbitrarily many charged impulses, and prove asymptotic equal sharing of proper time among the $N$ legs. The law holds in globally hyperbolic spacetimes and under a separate drift condition that allows closed timelike curves. Two flat examples show why the segment count alone is insufficient. In G\"odel's universe we find the greatest backward displacement for each number of rays $n\ge8$. The fuel exponent jumps from 16 to 18 just beyond a displacement of $0.138278\ldots$ in curvature units, then increases by two at each successive threshold. Lean verifies the displacement criterion from coordinate geodesic equations and two hyperbolic polygon results. For the fuel law it proves the limit from hypotheses on local vertex deformations and compactness of flight data. The remaining geometric arguments are given in the text.
\end{abstract}
\maketitle

\section{The law and its geometric meaning}
Fix events $p,q$ in a smooth time-oriented spacetime of signature $(-,+,\ldots,+)$, and future unit timelike velocities $u$ at $p$ and $w$ at $q$. We allow $p=q$ but exclude constant journeys. A null chain is a concatenation of nonconstant future null geodesic segments from $p$ to $q$. Let $N$ be the least such count, and write $\arcs_N$ for the minimizing chains. At an internal vertex of a minimal chain the adjacent directions are distinct, since otherwise the two segments merge. Even for a return to the same event, we distinguish departure from arrival.

A flight has finitely many future unit-speed timelike pieces of class $C^2$ up to the ends and finitely many instantaneous boosts. Their number may depend on the budget. In units $c=1$ let $D$ be total proper time and put
\begin{equation}\label{price}
 A=\int\|\nabla_U U\|\dd\tau+
 \sum\arcosh\!\big(-g(U^-,U^+)\big),\qquad
 F(T)=\inf_{0<D\le T}(e^A-1).
\end{equation}
Here $U$ is four-velocity. We charge the transitions from $u$ and to $w$. The ideal photon rocket carries all its fuel, receives no outside assistance and moves in a fixed metric. Equation~\eqref{price} gives the fuel mass divided by delivered mass by the relativistic rocket equation \cite{cgl,hn,nat}. There is no thrust ceiling.

Parametrize each ray of $P\in\arcs_N$ affinely on $[0,1]$. Write $K_i^-,K_i^+$ for its initial and final tangents. With $[v,z]=-2g(v,z)$ at a common vertex, put
\begin{equation}\label{weight}
 W(P)=[u,K_1^-]\left(\prod_{i=1}^{N-1}[K_i^+,K_{i+1}^-]\right)[K_N^+,w].
\end{equation}
For two future directions the bracket is positive whenever one is timelike or they are distinct null directions. Every tangent scale in this formula is fixed by the unit parameter interval. There is no additional factor joining the last ray back to the first.

\begin{thm}\label{main}
Suppose $2\le N<\infty$. Assume either that the spacetime is globally hyperbolic, or that the drift hypothesis of Section~\ref{sec:controls} holds. Then
\begin{equation}\label{law}
 \boxed{\displaystyle\lim_{T\downarrow0}T^{2N}F(T)
      =C=N^{2N}\min_{P\in\arcs_N}W(P)\in(0,\infty).}
\end{equation}
The same limit holds for $D=T$. Along any asymptotically optimal sequence one can extract $N$ ordered portions converging, after passage to a subsequence, to the rays of a minimizing chain. Each uses $T/N+o(T)$ proper time.
\end{thm}

Thus $\inf A=2N\log(1/T)+\log C+o(1)$ in fixed units. The exponent depends only on the number of rays. The coefficient records the metric, the individual rays and the endpoint velocities. The result concerns an infimum and leaves finite-$T$ attainment open. In particular $F(T/2)/F(T)\to 2^{2N}$.

\key{Context.} Chakrabarti, Geroch and Liang \cite{cgl} bound the change of Killing energy using integrated acceleration. Malament \cite{mal} treats integrated energy in G\"odel's model. Henriques and Nat\'ario \cite{hn} develop relativistic rocket optimality conditions. Manchak \cite{man} and Nat\'ario \cite{nat} study acceleration costs for closed timelike curves. Nolan \cite[Theorems 1 and 2]{nolan} relates timelike travel to broken light rays and proves the eight-segment minimum for a closed lightlike path in G\"odel's universe. His Comment~1 also discusses the cost of velocity jumps. A companion manuscript \cite{companion} gives a fourth-power obstruction to G\"odel's inverse-square estimate and an order bound for nearby returns. Er\"os, Rott and Xu \cite{erx} give a sharp relation between length and total curvature in a comparison neighbourhood. Section~6 explains how endpoint charges change the flat problem. Here we ask for the sharp asymptotic cost with arbitrary fixed endpoint velocities. Our proof is independent of the companion manuscript. The main steps are a deformation with controlled rapidities, a compactness argument for arbitrary steering and an optimization of the limiting coefficient.

\section{Realizing a chain without a nonconjugacy assumption}\label{sec:upper}
\begin{lem}\label{recovery}
In any smooth spacetime, let $P$ be a chain of $n\ge2$ rays with a genuine turn at each internal vertex. Given $\lambda_i>0$ with $\sum_i\lambda_i=1$, there exist flights of exact duration $T$ for all sufficiently small $T>0$ with
\[
 T^{2n}e^A\longrightarrow W(P)\prod_{i=1}^n\lambda_i^{-2}.
\]
\end{lem}
\begin{proof}
Subdivide the rays into finitely many pieces in convex normal neighborhoods. Each piece $j$ occupies a fraction $a_j>0$ of its original affine interval on ray $i=i(j)$. Keep the first and last event fixed. Treat all intermediate vertices as independent variables, including separate visits to the same event. For consecutive vertices $x_{j-1},x_j$, use the smooth signed squared interval
\[
 \sigma_j=g_{x_{j-1}}(\exp^{-1}_{x_{j-1}}x_j,\exp^{-1}_{x_{j-1}}x_j)
\]
in the chosen neighborhood. Write $V_j^-,V_j^+$ for the end tangents when this short piece itself is parametrized on $[0,1]$.

The map to all $\sigma_j$ has surjective differential at the given chain. Indeed a relation $\sum c_j\,d\sigma_j=0$ implies
\[
 c_j V_j^+=c_{j+1} V_{j+1}^-
\]
at every interior node by the first variation of geodesic energy. At a genuine turn both coefficients vanish. Since all tangents are nonzero the vanishing propagates in both directions. This argument works even when a whole original ray has conjugate endpoints.

Choose an invertible square minor of the differential, freezing the other vertex coordinates. On this slice the inverse function theorem gives a local smooth section that solves $\sigma_j=-a_j^2\lambda_{i(j)}^2T^2$, moving the vertices by $O(T^2)$ in fixed charts. The new geodesic pieces are future timelike by continuity of orientation and have proper times $a_j\lambda_i T$. At each end their unit tangents are
\[
 U_j^\pm=\frac{K_i(\text{corresponding parameter})}{\lambda_i T}+O(T)
\]
in a local smooth frame. At a subdivision node the two unit velocities differ by $O(T)$ in that frame. Since $g(U-V,U-V)=2(\cosh d(U,V)-1)$ for hyperbolic distance $d$, this boost costs $O(T)$. There are only finitely many such nodes. Equivalently, divide each short tangent $V_j^\pm$ by its fixed fraction $a_j\lambda_i$. At a subdivision node the difference of the resulting tangents vanishes at the base configuration. Half its metric square has both value and differential zero there. Evaluated on the section at $T^2$ and divided by $T^2$, this gives $\cosh d-1=o(1)$.

At every real turn use $\exp(\arcosh x)\sim2x$ as $x\to\infty$. Its mass factor is asymptotic to $[K_i^+,K_{i+1}^-]/(\lambda_i\lambda_{i+1}T^2)$. Launch and braking give $[u,K_1^-]/(\lambda_1 T)$ and $[K_n^+,w]/(\lambda_n T)$. Multiplication gives the claim.
\end{proof}

Equal shares minimize the product by arithmetic--geometric mean. This proves the upper bound in \eqref{law} with an infimum in place of a minimum. It uses no global hypothesis. In particular a subdivision introduced for the proof need not cost another power of $T$.

\section{Observer estimates and confinement}\label{sec:controls}
Choose a smooth future unit timelike field $Z$. Define the positive definite metric $g_Z=g+2Z^\flat\otimes Z^\flat$. Along a flight let
\[
 \gamma=-g(Z,U),\quad h=\log\gamma,\quad X=U/\gamma,\quad ds=\gamma\,d\tau .
\]
Thus $X=Z+v$ with $v\perp Z$, $|v|\le1$ and $|X|_{g_Z}\le\sqrt2$. Insert at each jump the shortest hyperboloid arc at the fixed event. Let $b$ be cumulative acceleration length along the resulting continuous velocity path. On inserts $ds=d\tau=0$, and $b$ increases by the boost distance. In a common piecewise smooth parameter write $a=\nabla U$ for the covariant velocity differential, so $g(a,U)=0$ and $\|a\|=db$ in the sense of rates.

Set $\psi(x,X)=g(\nabla_X Z,X)$. Differentiation gives
\begin{equation}\label{kin}
 dh=-g(Z,a)/\gamma-\psi\,ds,\qquad
 \nabla X=\psi X\,ds+B,\qquad B=\frac{a+g(Z,a)X}{\gamma}.
\end{equation}
Here $B\perp Z$ and
\begin{equation}\label{control}
 |dh|\le db+|\psi|\,ds,\qquad |B|_{g_Z}\le e^{-h}\,db .
\end{equation}
Indeed projecting $Z$ onto $U^\perp$ gives $|g(Z,a)|\le\sqrt{\gamma^2-1}\,db$. Also $\gamma^2 g(B,B)=g(a,a)-g(Z,a)^2/\gamma^2$. This proves both estimates even through a boost. Let $G$ denote differentiation along the normalized free flow $dx/ds=X$, $\nabla_s X=\psi X$ on the bundle $-g(Z,X)=1$, $g(X,X)\le0$. This is the geodesic flow with observer parameter, including the null boundary.

\key{Drift hypothesis.} Suppose $g_Z$ is complete and $|\psi|$ is bounded on this bundle. Assume there is a smooth real function $t$ on spacetime with $dt(X)\ge-B_0$ there. In a uniform collar $-g(X,X)\le\eta$, with $\eta>0$, of the null boundary, suppose a smooth scalar $f(x,X)$ and its derivative in the velocity fibre are uniformly bounded in the indicated metric, and
\begin{equation}\label{drift}
 G(t+f)\ge c>0.
\end{equation}
We allow $t$ to decrease on portions of causal curves. These conditions concern only the metric and the free flow. Section~\ref{sec:godel} verifies them in a chronology-violating example.

\begin{lem}\label{compact}
Suppose $T\downarrow0$, $D\le T$ and $A\le2N L+O(1)$ where $L=\log(1/T)$. Under either hypothesis of Theorem~\ref{main}, the images stay in one compact set and have uniformly bounded $s$-length. One can select at most $N$ disjoint ordered intervals on which $\gamma$ tends uniformly to infinity, with the complement having $s$-length $o(1)$. On these intervals the sum of the integrals of $|B|_{g_Z}$ tends to zero.
\end{lem}
\begin{proof}
In the globally hyperbolic case the causal diamond is compact. A smooth temporal function exists by \cite{bs}, and its derivative is bounded below by a positive constant on the compact bundle of normalized future directions over this diamond. This bounds $S=\int ds$ and $|\psi|$ is bounded on the same bundle.

In both cases choose $0<\alpha<1/(2(N+1))$. Retain the components of $\{h>\alpha L\}$ that reach $(1-\alpha)L$. Their endpoints have $h=\alpha L$ for large $L$ since the prescribed endpoint velocities are fixed. To select them in order, take the first hit of the high level, the last low point before it and the first low point after it. Continue from that right endpoint. Each interval uses at least $2(1-2\alpha)L$ of the variation budget $b+C_0s$, so this terminates even if there are infinitely many smaller oscillations. The omitted $s$-length is at most $Te^{(1-\alpha)L}=T^\alpha$, and the retained intervals have total perturbation at most $T^\alpha A=o(1)$. By counting the rise and fall of $h$ on each retained component,
\begin{equation}\label{count}
 2m(1-2\alpha)L\le A+C_0 S,\qquad C_0=\sup|\psi|.
\end{equation}

Under the drift hypothesis the retained intervals lie in the collar for large $L$. Integrating \eqref{drift} there costs at most $2\sup |f|$ per interval in endpoint terms and $\sup|d_X f|\int |B|_{g_Z}$ in steering error. On omitted portions $dt\ge-B_0\,ds$. Hence
\[
 c(S-T^\alpha)\le t(q)-t(p)+2m\sup |f|+o(1)+B_0T^\alpha .
\]
Thus $S=O(1+m)$. Substitution in \eqref{count} gives $m\le N$ eventually since $(N+1)(1-2\alpha)>N$. The same count follows immediately in the globally hyperbolic case. Now $S$ is bounded in both cases, and completeness in the drift case gives compact containment by Hopf--Rinow since the $g_Z$-length is at most $\sqrt2 S$.
\end{proof}

\section{The lower bound and its coefficient}
\begin{proof}[Proof of Theorem~\ref{main}]
Consider any sequence as in Lemma~\ref{compact}. Choose a parallel orthonormal frame along each flight from the same initial frame, keeping it fixed on inserted arcs. These frames lie in a compact part of the frame bundle. Indeed the difference of the Levi-Civita connections of $g$ and $g_Z$ is bounded over the compact set visited, so Gronwall's inequality bounds the $g_Z$-norm of each parallel vector by a constant times its initial norm. Orthonormality prevents degeneration.

Use the parallel frame to identify all velocities on each flight with one copy of Minkowski space. Write $U=\Gamma(1,\mathbf v)$ in it, with future time axis, and put $d\ell=\Gamma\,d\tau$. The ratios $\Gamma/\gamma$ and $\gamma/\Gamma$ are uniformly bounded by compactness. Formula~\eqref{kin} in this parallel frame, whose time axis has zero derivative along the curve, gives
\[
 |d\mathbf v|\le db/\Gamma .
\]
On every retained interval $\mathbf v$ thus varies by $o(1)$, and its norm tends uniformly to one. The omitted $\ell$-length is $o(1)$.

Pass to a subsequence fixing $m$, and take limits of the $\ell$-lengths $l_i$ of the retained intervals, their initial frames and their normalized velocities. Denote the limiting lengths by $s_i$ and the limiting velocities by $k_i=(1,\mathbf n_i)$ in frame coordinates. On inserts the frame does not change, although the velocity may. The lifted paths of positions and frames converge on each interval to the parallel lift of a null geodesic with frame velocity $k_i$ for length $s_i$. To see this, the frame lift obeys the horizontal ODE with coefficients $(1,\mathbf v)$ against $d\ell$. Its vector fields are smooth on a neighborhood of the compact set of frames. Embed the frame bundle smoothly in Euclidean space. Extend the horizontal fields near this compact set by a tubular retraction and cut them off smoothly outside a larger compact neighbourhood. Rescale each interval of positive $\ell$-length to $[0,1]$. Its lifted path, after collapsing inserts, has right derivative equal to the horizontal field with coefficients $l_i(1,\mathbf v)$, using the outgoing velocity at a jump. Replacing these coefficients by $s_i k_i$ makes a uniformly $o(1)$ error. Gronwall's inequality and continuity in the starting frame give uniform convergence. The limiting path stays in the original compact set, so it solves the unmodified equation. Intervals of zero length are constant in this lift. The gaps move the frame and position by $o(1)$.

Total limiting length is positive. For $p\ne q$ use the $g_Z$-distance. For $p=q$ every nonconstant future causal loop leaves a fixed small neighborhood of $p$ admitting a local time coordinate, so its length is bounded below as well. Dropping zero lengths and merging aligned rays would give a chain with at most $N$ segments. Minimality forces exactly $N$, all lengths positive and all internal turns genuine. Call this chain $P$. Its affine tangents in the limiting parallel frame are $s_i k_i$.

Let $D_i$ be the proper time used on the $i$th retained interval. Choose a point of maximum $\Gamma_i$ on its closure. For large indices,
\[
 \Gamma_i\ge l_i/D_i,\qquad D_i>0,\qquad \sum D_i\le T .
\]
The developed velocity path in the unit hyperboloid has length $A$. Bound that length below by the sum of hyperbolic distances through the chosen velocities in order, including the prescribed endpoints. For an explicit proof fix the first velocity $V$ of each intervening subpath and put $x=-g(V,U)$, $x\ge1$. Projection onto $U^\perp$ gives $|x'|^2\le(x^2-1)(b')^2$. For $\epsilon>0$ the derivative of $\arcosh(x+\epsilon)$ is at most $b'$. Sum over smooth pieces, including inserts, and send $\epsilon$ to zero. This also covers contact with $x=1$. The final frame components of $w$ converge to its components in the final parallel frame of $P$. All limiting adjacent pairings are strictly positive in the bracket convention. As in Lemma~\ref{recovery}, exponentiating the distance sum gives
\begin{align}
 e^A&\ge (1+o(1))\,W(P)\prod_{i=1}^N(\Gamma_i/s_i)^2,\notag\\
 T^{2N}e^A&\ge (1+o(1))\,W(P)\prod_{i=1}^N(T/D_i)^2
 \ge (1+o(1))\,N^{2N} W(P).\label{liminf}
\end{align}
For example, writing $V_i$ for the sampled velocities in this one frame, let $r_i=\Gamma_i^{-1}$ and set $r_0=r_{N+1}=1$ for the prescribed endpoints. Then $r_i r_{i+1}(-g(V_i,V_{i+1}))$ tends to the corresponding negative pairing of normalized directions. With $z$ this scaled pairing and $b=r_i r_{i+1}$, the scaled boost factor is $z+\sqrt{z^2-b^2}$, tending to twice the limiting pairing. Each internal $r_i$ occurs twice. Similarly the factors $s_i$ in \eqref{weight} occur twice each, explaining the normalization in the first line. This step uses parallel transport along the actual flights, so even a gap with a very large change of velocity incurs the required cost.

Take a sequence approaching the lower limit of the scaled infimum, using flights within $o(1)$ in scaled mass. Lemma~\ref{recovery} gives the cost hypothesis of Lemma~\ref{compact}. By \eqref{liminf} the resulting chain attains the infimum of $W$, which is therefore positive. The upper and lower limits coincide. Subtraction of one does not change the limit, and the upper construction uses all of $T$. For an asymptotically optimal sequence the inequalities force the product of $y_i=ND_i/T$ to tend to one. Indeed the first factor $N^{2N}W(P)$ is at least $C$ and the remaining multiplier is $(\prod y_i)^{-2}\ge1$. Since $\sum y_i\le N$, the inequality $\log u\le u-1$ at $u=\sqrt{y_i}$ gives
\[
 0\le\sum_i(\sqrt{y_i}-1)^2\le-\log\prod_i y_i\to0 .
\]
This proves the time-sharing assertion, including the vanishing relative duration of the gaps.
\end{proof}

\key{Compact data used in the proof.}
Fix a bound on $T^{2N}e^A$. For all sufficiently small $T$ the selection above has exactly $N$ intervals of positive $\ell$-length, uniformly over this sublevel. Otherwise a sequence of exceptions would contradict minimality by the same extraction. Record $T$, the $l_i$ and the $N+1$ scaled pairings $r_i r_{i+1}(-g(V_i,V_{i+1}))$. These coordinates are bounded by the frame and length bounds. Their closure is compact. Any point of this closure with first coordinate zero is approached by actual records with $T\to0$. Applying the extraction to that sequence identifies the other coordinates with positive lengths and normalized pairings of a single limiting chain. Thus the compactness hypothesis used below can be met with the first coordinate as defect, without assuming convergence of all minimizing flights.

\section{How far can a given number of rays go in G\"odel's universe?}\label{sec:godel}
Use units in which the horizontal plane has curvature $-1$ and take the simply connected model \cite{model}
\[
 g=-(dt+k\omega)^2+\frac{dx^2+dy^2}{y^2}+dz^2,\qquad
 \omega=dx/y,\quad k=\sqrt2,\quad y>0.
\]
Here $x,t,z$ range over $\R$. The rocket leaves and returns to the same dust line with $u=w=Z=\partial_t$ and $\Delta t=-\delta$, $\delta\ge0$. Thus $\delta$ is the elapsed dust time backwards, distinct from the positive time aboard the rocket.

\begin{thm}\label{threshold}
For $n\ge8$ the largest backward shift achievable with $n$ null rays is
\begin{equation}\label{bn}
 b_n=n\pi-2k(\pi+n\theta_n),\qquad
 \theta_n=\arcsin\!\left(\frac{\cos(\pi/n)}{k}\right).
\end{equation}
All shifts in $[0,b_n]$ occur, and no chain with fewer than eight rays gives a nonnegative backward shift. For fixed $\delta$ put $N=\min\{n\ge8:\delta\le b_n\}$. Then $F(T)\sim C(\delta) T^{-2N}$ with $C(\delta)$ given by \eqref{law}. In particular
\begin{equation}\label{exactC}
 C(b_n)=n^{2n}\,4\pi^2\big(4\pi^2\sin^2\theta_n\big)^{n-1}.
\end{equation}
\end{thm}

\begin{center}
\small
\begin{tabular}{@{}lcr@{}}
\toprule
Fixed backward shift & Upper endpoint (rounded) & Fuel order\\
\midrule
$0\le\delta\le b_8$ & $0.138278$ & $T^{-16}$\\
$b_8<\delta\le b_9$ & $0.887896$ & $T^{-18}$\\
$b_9<\delta\le b_{10}$ & $1.668261$ & $T^{-20}$\\
$b_{10}<\delta\le b_{11}$ & $2.471955$ & $T^{-22}$\\
\bottomrule
\end{tabular}
\end{center}
The case $\delta=0$ recovers Nolan's minimum \cite[Theorem~2]{nolan}. The endpoint convention matters. At $\delta=b_n$ the small extra boosts allowed by Lemma~\ref{recovery} suffice even at the extremal displacement. The limit here is pointwise in $\delta$.

\key{Free motion and drift.}
The field $Z$ is unit Killing, so $\psi=0$ and $s$ is affine on each free ray. The metric $g_Z$ is uniformly equivalent to the complete Riemannian product metric since $|\omega|_{\hyp}=1$. Set $\xi=x'/y$, $\upsilon=y'/y$ and $\zeta=z'$ with primes denoting $s$-derivatives. Then $t'=1-k\xi$, $\xi^2+\upsilon^2+\zeta^2\le1$. Along free motion the Euler--Lagrange equations give
\[
 \xi'=-(k-\xi)\upsilon,\qquad \upsilon'=(k-\xi)\xi,\qquad \zeta'=0.
\]
Indeed, differentiating $g(\dot x,\dot x)/2$ before imposing $t'+k\xi=1$ gives the momenta $-1,(\xi-k)/y,\upsilon/y,\zeta$ in order. Only the third can vary, with derivative $(k\xi-\xi^2-\upsilon^2)/y$. Following the drift calculation in \cite{companion}, take $f=\upsilon(10/9+k\xi/3+2\xi^2/9)$. Direct substitution gives
\[
 G(t+f)=\tfrac13+\tfrac23\xi^2(1-\xi^2)
 +(k-\xi)(k/3+4\xi/9)(1-\xi^2-\upsilon^2)\ge\tfrac13 .
\]
The polynomial and its fibre derivative are bounded in this orthonormal frame. Thus Theorem~\ref{main} applies as soon as the count is known.

\key{A single ray.}
The horizontal projection onto $\hyp$ has constant speed $v=(\xi^2+\upsilon^2)^{1/2}$. For $v>0$ its direction in the frame $(y\partial_x,y\partial_y)$ rotates at rate $k-\xi$ and the frame contributes $\xi$, so its signed geodesic curvature is $k/v$. It traces a positively oriented circle of radius $\operatorname{arctanh}(v/k)$, since a hyperbolic circle of radius $R$ has curvature $\coth R$ and the initial point and tangent determine the curve. For $v=0$ the projection is stationary. Consequently the distance $r$ from the starting projection never exceeds
\[
 d_*=2R_*,\qquad R_*=\operatorname{arctanh}(1/k)=\operatorname{arsinh}1 .
\]

There is also a direct coordinate check of this diameter bound. The two constants $A=(k-\xi)/y>0$ and $B=Ax-\upsilon$ follow by differentiation. For two velocities $(u,v)$ and $(w,z)$ in the horizontal unit disk put $r_1=k-u$, $r_2=k-w$. The vectors
\[
 (1/r_1-k,v/r_1),\qquad (1/r_2-k,z/r_2)
\]
belong to that disk by expansion using $k^2=2$. Bounding their dot product below by $-1$ gives $1-k(r_1+r_2)+3r_1r_2+vz\ge0$. Together with the original disk inequalities this gives $(u-w)^2+(v-z)^2\le4r_1r_2$. Substituting the constants shows that $(\Delta x)^2+(\Delta y)^2\le4y_1y_2$. Thus the hyperbolic distance $d$ satisfies $\sinh(d/2)\le1$.

Let $e$ be the oriented geodesic chord of the projection, with length $d$. Use polar coordinates $(r,\phi)$ about its starting point. The smooth form $\omega_0=(\cosh r-1)d\phi$ and $\omega$ have the same exterior derivative, the hyperbolic area form. Write $\omega=\omega_0+d\chi$ and $\tilde t=t+k\chi$ so $\Delta\tilde t=\Delta t+k\int_e\omega$. With $b(r)=k\tanh(r/2)\le1$ and $j=\sinh r\,\phi'$, we have $r'^2+j^2\le1$. Cauchy--Schwarz gives
\[
 \tilde t'=1-b(r)j\ge\sqrt{1-b(r)^2}\,|r'|.
\]
Integration gives
\begin{equation}\label{chord}
 \Delta t+k\int_e\omega\ \ge H(d),\qquad
 H(d)=\int_0^d\sqrt{1-k^2\tanh^2(r/2)}\dd r .
\end{equation}
\key{Passage through the origin.}
Here is a coordinate justification that does not require counting the visits to $r=0$. With initial horizontal point $(a,b)$ and $u=x-a$, put
\[
 D_r=\frac{u^2+(y-b)^2}{4by}=\sinh^2(r/2),\quad
 A_1=\frac{u}{2b},\quad A_2=\frac{y^2-u^2-b^2}{4by},\quad
 \chi=2\arctan\frac{u}{y+b}.
\]
This $\chi$ is the integral of $\omega$ along the chord from $(a,b)$. On a vertical chord it vanishes, and on $(c+R\cos\varphi,R\sin\varphi)$ the form is $-d\varphi$, giving the stated half-angle expression. Set $V=A_1\xi+A_2\upsilon$ and $J=A_1\upsilon-A_2\xi$. Then
\[
 A_1^2+A_2^2=D_r(1+D_r),\quad D_r'=V,\quad
 V^2+J^2\le D_r(1+D_r),\quad
 \tilde t'=1-\frac{kJ}{1+D_r}\ge0
\]
since $D_r\le1$. For $d>0$ take the first hit of the terminal radius and the last zero before this hit. Between them $0<r<d$ and $(r',j)=(V,J)/\sqrt{D_r(1+D_r)}$. There $\tilde t-H(r)$ is nondecreasing. Use continuity at the two ends and monotonicity of $\tilde t$ elsewhere. For $d=0$ the corrected clock still increases strictly overall, since its initial derivative is one and the duration is positive.

Equality holds on the first outward part of a planar null circle. Indeed the conserved polar angular momentum vanishes at the origin, giving $\sinh^2 r\,\phi'=k(\cosh r-1)$, or $j=b(r)$. More explicitly, the hyperbolic cosine law on the circle gives $\sinh(r/2)=\sin(s/2)$ for $0\le s\le\pi$ since $\sinh R_*=1$. The opposite point is reached after $s=\pi\sinh R_*=\pi$. The semicircular cap has area $\pi(\cosh R_*-1)=\pi(k-1)$, whence
\[
 H(d_*)=\pi-k\pi(k-1)=\pi(k-1).
\]
For comparison with the formal calculation, put $x=d/2$. The same radial integral has the closed expression
\begin{equation}\label{closedH}
 H(2x)=2\left[k\arcsin(k\tanh x)-\arcsin(\sinh x)\right].
\end{equation}
It vanishes at zero and has derivative $2\sqrt{1-\sinh^2 x}/\cosh x$ in $0<x<R_*$. This derivative decreases, and the formula extends continuously to both ends. No derivative of an inverse sine at 1 is required. Concavity now gives $H(d)\ge H(d_*)d/d_*$. This bound allows vertical motion, long arcs and extra revolutions.

\key{Realizing an oriented chord.}
For a unit bearing $(u_1,u_2)$ set
\[
 \binom{P}{Q}=
 \begin{pmatrix}\sin s&-k(1-\cos s)\\ k(1-\cos s)&\sin s\end{pmatrix}
 \binom{u_1}{u_2},\quad w_0=2-\cos s-Q,\quad c=k-u_1 .
\]
The identity $w_0^2+(w_0')^2=2kcw_0-c^2$ implies $w_0>0$. Substitution gives a planar null solution
\[
 x=a+bP/w_0,\quad y=b/w_0,\quad \xi=k-c/w_0,\quad
 \upsilon=-w_0'/w_0,\quad z'=0,\quad t'=1-k\xi .
\]
For the desired end $(x_1,y_1)$ take $s=2\arcsin(\sinh(d/2))\in(0,\pi]$. The required pair $((x_1-a)/y_1,2-\cos s-b/y_1)$ has squared norm $(1-\cos s)(3-\cos s)$ by the distance formula. This is exactly the squared dilation of the matrix, which is positive even at $s=\pi$. Its inverse supplies a unit bearing. Along the solution $D_r=\sin^2(s/2)$ and $J=kD_r$, so the corrected time is $H(d)$. Translations in $t,z$ join successive lifts. The isometries $(x,y)\mapsto(\lambda x+\mu,\lambda y)$, $\lambda>0$, place the first vertex on any prescribed dust line.

\key{All chords together.}
For a closed list of $n\ge 3$ geodesic chords of perimeter $P>0$ in $\hyp$ let $d=P/n$. Its signed area satisfies
\begin{equation}\label{isop}
 \oint\omega\le n\,a_n(d),\qquad
 a_n(d)=\pi-2\pi/n-2\arcsin\!\left(\frac{\cos(\pi/n)}{\cosh(d/2)}\right).
\end{equation}
For clarity, first maximize signed area for the given side lengths. Walter's signed area formula and maximality theorem \cite[Section~2 and Theorem~4.9]{walter} reduce this to an oriented convex polygon or zero area in the collinear extremal case. The regular polygon then maximizes area at fixed perimeter \cite[Theorem~1]{dg}. Thus crossings cannot improve the bound. Repeated vertices or zero sides are handled by continuity, perturbing the vertices before taking the limit. The formula follows from the right triangle with vertices the centre, a vertex and an adjacent side midpoint, followed by Gauss--Bonnet. For equal positive sides, equality requires the positively oriented regular polygon.

Sum \eqref{chord}, then use \eqref{isop}. If $P=0$ total time is positive. Otherwise
\begin{equation}\label{scalar}
 \frac{-\Delta t}{kn}\le a_n(d)-c_*d,\qquad c_*=\frac{\pi(k-1)}{k d_*},\qquad 0<d\le d_* .
\end{equation}
For fewer than seven chords pad the list to seven with zero sides. For $n\ge7$ put $c_n=\cos(\pi/n)$ and $z_0=\sinh^2(d/2)$. Then
\[
 (a_n'(d))^2=\frac{c_n^2 z_0}{(1+z_0)(1+z_0-c_n^2)} .
\]
Since $a_n'\ge0$, the sign of $a_n'-c_*$ equals that of the concave quadratic
\[
 Q(z_0)=c_n^2 z_0-c_*^2(1+z_0)(1+z_0-c_n^2).
\]
Here $Q(1)>0$. Indeed $c_n>0.899$ by $\cos x\ge1-x^2/2$, and $c_*<0.58$ by $R_*=\log(1+k)>0.8$, using $\log y\ge 2(y-1)/(y+1)$ for $y\ge1$ by differentiation. Thus after any nonnegative derivative of $a_n(d)-c_*d$ the derivative is strictly positive up to $d_*$. If an interior value were at least both endpoint values, the mean value theorem on the two subintervals would contradict this sign rule. After multiplication by $kn$, the endpoint values are zero and $b_n$ as in \eqref{bn}.

The bounds $-0.570<b_7<-0.569$ and $0.13827<b_8<0.13829$ follow by elementary series estimates documented below. Hence every list of at most seven rays has positive time change. For $n\ge8$, $b_n/n$ increases strictly to $\pi(1-1/\sqrt2)>0$. Indeed $x+\arcsin(\cos x/k)$ has derivative $1-\sin x/\sqrt{1+\sin^2 x}>0$ at $x=\pi/n$. Thus the positive thresholds increase without bound. Padding applies only to the exclusion argument. It does not introduce a zero-duration ray into a realizing flight.

\key{Attainment and equality.}
Use positively oriented regular polygons with side $d\in(0,d_*]$. Such a polygon has circumradius $R_d$ given by $\sinh R_d=\sinh(d/2)/\sin(\pi/n)$. On each edge connect its endpoints by the first outward planar null arc. Rotations about its starting point allow every bearing, and $t$ is then fixed by lifting. The total change is $n(H(d)-k a_n(d))$. It is positive for small $d$ since $H'(0)=1$ and $a_n'(0)=0$, and equals $-b_n$ at $d_*$. Continuity realizes every required shift.

At the upper endpoint \eqref{scalar} forces $d=d_*$. Equality in the mean forces every chord to be a diameter. Equality in \eqref{chord} forces a planar semicircle without extra revolutions. The chords form a regular polygon with interior angle $2\theta_n$. 

For a direct check of rigidity, differentiating the preceding coordinate expressions along any free ray gives $J'=kV$, hence $J=kD_r$, and
\[
 D_r''=(D_r+\tfrac12)(\xi^2+\upsilon^2)-2D_r .
\]
At $D_r=1$ the identity $V^2+J^2=D_r(1+D_r)v^2$ forces $v=1$. Thus $D_r''+D_r=1/2$ with zero initial data, giving $D_r=\sin^2(s/2)$. The clock rate $(1-D_r)/(1+D_r)$ excludes any extension beyond the first maximum at equality. The gradient $(A_1,A_2)$ at the end equals $k(\upsilon,-\xi)$ by $J=k$ and equality in Cauchy--Schwarz. At the start, the gradient measured from the other endpoint has the same expression in the initial velocity, by substituting the two conserved quantities $A,B$ above. The two gradients at a regular vertex have dot product $2\cos(2\theta_n)$, so the successive unit velocities have dot product $\cos(2\theta_n)$.

Each affine tangent has dust energy $\pi$. Both endpoint brackets in \eqref{weight} equal $2\pi$, and each of the $n-1$ internal brackets equals $4\pi^2\sin^2\theta_n$. This proves \eqref{exactC} and completes the proof of Theorem~\ref{threshold}.\hfill$\square$

\key{Relation to Nolan's calculation.}
Nolan explicitly gives the eight-ray displacement $2m\simeq-0.0691$ on the axis in his units \cite[arXiv version, pp.~30--31, Eq.~(202) and Section~V]{nolan}. In polar gauge put $r_{\rm N}=\sinh(r/2)$, $\tau_{\rm N}=\tilde t/2$ and $\zeta_{\rm N}=z/2$. Our metric is four times his dimensionless metric. His minimum $m$ of $\tau_{\rm N}$ after four rays satisfies $-4m=b_8$, using
$\arctan(\sqrt{95-64\sqrt2}/7)=\pi-4\theta_8$
by the double-angle formulas, with both angles in $(0,\pi/2)$. Thus Nolan already gives the eight-ray value. The polygon proof establishes optimality for eight and treats odd and even counts together.

\section{Checks and limits of the law}
\key{An exact flat benchmark.}
Let $p=(0,\mathbf0)$, $q=(H,\mathbf0)$ in Minkowski space, $H>0$, and take both endpoint velocities equal to the rest vector $u$. For $0<T<H$,
\begin{equation}\label{flat}
 \inf A=4\arcosh(H/T),\qquad F(T)\sim16H^4T^{-4}.
\end{equation}
In fact the velocity path including boosts is a closed loop of length $A$ in the unit hyperboloid. Split the loop into halves of equal length with endpoints $u,v$ and let $m$ be the geodesic midpoint of $u,v$. For every velocity $U$ on either half write $a=d(U,u)$ and $b=d(U,v)$. Then $a+b\le A/2$ and
\[
 -g(m,U)=\frac{\cosh a+\cosh b}{2\cosh(d(u,v)/2)}
 \le\cosh((a+b)/2)\le\cosh(A/4),
\]
using $|a-b|\le d(u,v)$. Integration gives $H\le -g(m,q-p)\le T\cosh(A/4)$. Two opposite coasting legs of equal duration and Lorentz factor $H/T$ give equality. The two null legs have $W=H^4$, in agreement with \eqref{law}.

Er\"os, Rott and Xu \cite[Theorem~1.1 and Lemma~4.1]{erx} give the flat comparison $D\ge H/\cosh(\kappa/2)$ with total curvature $\kappa$ internal to the curve. In the symmetric two-coast solution the internal turn costs $2\arcosh(H/T)$ and the endpoint boosts together cost just as much. One cannot assume that split for a general trajectory. The closed velocity loop gives the bound for the total charge directly.

\key{Failure without confinement.}
Delete the sphere $t=H/2$, $|\mathbf x|=H/2$ from this spacetime. This removes every possible vertex of a two-ray connection. Three rays still work, via $(H/4,H/4)$ and $(3H/4,-H/4)$ along one spatial axis. At the deleted time the middle ray is at the origin. Yet every flat optimizer just constructed turns strictly inside the sphere. The flat lower bound also persists, so $N=3$ while the exponent is four. The limiting two-ray chain leaves the manifold.

\key{Failure for one ray.}
Instead take the flat spatial circle of circumference $H$ with unbounded time. This cylinder is globally hyperbolic. A single null ray winds once from $p$ to $q$. Every timelike flight between them has zero winding, since a nonzero winding needs spatial length at least $H$. It lifts to the flat problem, so the exponent is again four. This shows why a genuine turn matters even when timelike connections exist. Compare the winding example in \cite[Remark~4.8]{erx}, where the approximating geodesics may vary their endpoints. Here both events are fixed.

\key{A change of metric.}
Under $\hat g=\Omega^2 g$ for a smooth positive $\Omega$, global hyperbolicity and the unparametrized null chains are preserved. With endpoint velocities rescaled to unit length, the weight transforms by
\[
 \widehat W(P)=
 \frac{W(P)\prod_i I_i^2}
 {\Omega(p)\Omega(q)\prod_{i=1}^{N-1}\Omega(p_i)^2},
 \qquad I_i=\int_0^1 \Omega(P_i(r))^2\dd r ,
\]
where $p_i$ are the internal turns and $P_i$ are the original affine rays. Indeed the new affine tangent is $I_i\Omega^{-2}K_i$ by the conformal connection formula. Substitution in \eqref{weight} proves the identity. In particular constant scaling $\Omega=\lambda$ multiplies $C$ by $\lambda^{2N}$, as required by the units of proper time.

\section{Scope and reproducibility}
The count controls the cost for fixed endpoints, fixed velocities and an ideal photon exhaust. Extra constraints on thrust, external deflections, a changing target or a varying metric require separate analysis. Away from the thresholds, the variational formula in \eqref{law} need not identify the optimal shape explicitly. The regular construction used for reachability does not by itself minimize $W$ at interior shifts.

\key{Formal verification.}
\sourcearchive\ The Lean 4.28.0 project uses Mathlib v4.28.0. Its 19 modules have 237 named theorem reports and kernel replays. The reports use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The formalization is partial. We describe the geometric inputs precisely so that the conditional statements can be checked separately from their applications.

\key{Fuel law.}
In \texttt{Fuel.chart\_limit}, $M(T)$ is the set of attainable initial-to-delivered mass ratios, and $Q(P)$ lists the negative pairings of \eqref{weight} before doubling. In addition to a nonempty chain type, positive pairings and lower-bounded mass sets, the theorem uses the following data.
\begin{itemize}
\item \texttt{Slice} specifies a transverse chart, with invertible differential, continuous corner pairings and first-order vanishing at artificial joins. Solutions of the interval equations must give admissible flights. Lean constructs the local section and proves convergence of the subdivision factor. The propagation of the rank relation is checked separately. Normal neighbourhoods, first variation and the realization of the chart by geodesic pieces are written inputs.
\item \texttt{Envelopes} supplies measurements on each bounded scaled sublevel, with small defect, length and time bounds and finite energy traces. \texttt{Identifies} requires that zero defect in the compact set give positive data of a chain, as explained at the end of Section~4. Lean proves the distance bound from the traces and extracts a subsequence. It also checks the rest-frame inequalities, selection of the high intervals, the scalar count and a Gronwall estimate for frame trajectories. Constructing the parallel development and proving compact containment and identification from the two spacetime hypotheses remain written arguments.
\end{itemize}
Lean deduces the attained minimum and limit in \eqref{law}. The result \texttt{Fuel.equal\_time} gives stability for samples attaining the limiting bound. The flat two-coast family for $H=2$ gives 256 in \texttt{Flat.benchmark}. Optimality over all flat flights uses Section~6.

\key{Displacements.}
The coordinate proof starts with unit dust energy. \texttt{Threshold.metric\_iff} checks the momentum equations by differentiating the metric Lagrangian. For a closed list of coordinate rays, \texttt{Threshold.Vertices.coordinates\_iff} proves reachability exactly when $n\ge8$ and $\delta\le b_n$ for $\delta\ge0$. Its two plane hypotheses are \texttt{Comparison}, inequality~\eqref{isop} for ordered vertices, and \texttt{RegularPolygons}, existence at each positive side length with the stated area. Lean proves the ray projection, explicit lift, optimization and threshold bounds, including the table enclosures. With \texttt{EqualityCase}, the plane angle identity at equality, it derives the durations and corner pairings. The theorem \texttt{endpoint\_limit} combines these with the fuel hypotheses and a coordinate representation of each chain to give \eqref{exactC}. For the identification, a nonzero future null tangent has positive dust energy. This energy is constant along an affine geodesic by the Killing equation. A constant rescaling therefore gives unit dust energy and the coordinate equations above. Conversely, the Euler--Lagrange equations of the nondegenerate metric give affine geodesics. Constant translations join the time and vertical increments, and the unit-interval affine tangent is the normalized tangent times the ray duration. This interpretation, the plane theorems, and the global drift and completeness arguments are supplied in the text. No end-to-end verification of either spacetime theorem is claimed.

\key{Independent checks.}
\texttt{Check.py} uses rational series enclosures and a separate floating-point integration of the free equations. For $n=8,9,12$ at $\gamma=12500$ it gives $T^{2n}e^A/C(b_n)$ of $1.00207$, $1.00229$ and $1.00297$ for flights with a small extra turn per side. \texttt{Conformal.py} checks the two-coast coefficient in four time-dependent or constant conformal metrics. \texttt{Stress.py} tests signed areas on 14,800 irregular lists, checks 240 free solutions, reconstructs 15 circuits and challenges \eqref{flat} on 3,000 closed spatial itineraries. These calculations test the constructions. Optimality follows from the lower bound.

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}
\clearpage\begingroup\selectfont

\endgroup
\end{document}